\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Intervals in the poset of graphs}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\GG}{\mathcal G}
\newcommand{\MM}{\mathcal M}
\newcommand{\WW}{\mathcal W}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\EE}{\mathbb E}
\newcommand{\Cat}{\mathrm{Cat}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\file}[1]{\texttt{#1}}

\title{Intervals in the poset of graphs}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
We study the intervals of the set of all finite graphs, ordered by the relation of being an induced subgraph, and answer
questions of Smith from 2019. First, almost all intervals $[H,G]$ in which $G$ has $n$ vertices are Boolean lattices as
$n\to\infty$. So almost all intervals are shellable, and their M\"obius function is not $0$. Second, we prove two conjectures on
the M\"obius function $\mu$: if $x+y=n$, then $\mu(nK_1,xP_5+yP_4)$ is, up to the sign $(-1)^y$, an entry of the triangle of
Schr\"oder numbers, and $\mu(nK_1,nX)$ is the $n$th Catalan number if $X$ is the house graph. More generally we find
$\mu(nK_1,nX)$ for all $21$ connected graphs $X$ with five vertices. The proof sums out small components and comes down to one
algebraic equation for a generating function. Third, Goldberg in the 1960s for the intervals $[K_1,G]$, and Smith for all
intervals, also in the poset of connected graphs, conjectured that the number of graphs with $k$ vertices first increases and
then decreases with $k$. An example of Stanton in Young's lattice shows that this is false, as Vatter noted for the first poset.
It leads to graphs with $24$ vertices. We give the smallest counterexamples. They have eight vertices, and seven in the case of
connected graphs.
\end{abstract}

\maketitle

\section{Introduction}

\subsection*{The poset of graphs}

All graphs in this paper are finite and simple, and isomorphic graphs are not distinguished. We write $H\le G$ if $H$ is an
induced subgraph of $G$, that is, if $H$ arises from $G$ by deleting vertices. This is a partial order on the set $\GG$ of
all graphs, and the empty graph $0$, which has no vertices, is its least element. The interval $[H,G]$ consists of all graphs
$F$ with $H\le F\le G$. Its rank is $|G|-|H|$, where $|G|$ is the number of vertices of $G$. Let $\GG^c$ be the set of all
connected graphs with the same order. We write $G+H$ for the disjoint union of two graphs and $nG$ for the disjoint union of $n$
copies of $G$, and $K_r$, $P_r$ and $C_r$ for the complete graph, the path and the cycle with $r$ vertices. So $nK_1$ consists
of $n$ isolated vertices.

Smith \cite{Smith} studied the intervals of $\GG$ in 2019 and stated several conjectures and questions about them. (Smith allows
loops and multiple edges unless something else is said. This makes no difference for a single interval $[H,G]$ with a simple graph
$G$, because the induced subgraphs of $G$ are simple too.) The same order was considered before by Sloss \cite{Sloss}, in
connection with differential posets. Leach and Walsh \cite[Theorem~6]{LW} proved that the interval $[0,G]$ is a lattice if and
only if $G$ or its complement is complete multipartite. Thatte \cite{Thatte} used these intervals, with multiplicities, in
connection with the reconstruction conjecture, and Sykes \cite{Sykes} proved elementary properties of them (quoted from the review
in zbMATH). This paper has three parts: what almost all intervals look like, values of the M\"obius
function for some special intervals, and the smallest intervals that are not unimodal.

\subsection*{Almost all intervals}

The \emph{Boolean lattice} of rank $r$ is the set of all subsets of a set with $r$ elements, ordered by inclusion.

\begin{theorem}\label{thm:almost}
Among all intervals $[H,G]$ of $\GG$ with $|G|=n$, the proportion of those that are isomorphic to a Boolean lattice tends to $1$
as $n\to\infty$. The same is true

\textup{(a)} for the intervals with $|G|\le n$;

\textup{(b)} for the intervals with $|G|=n$ and rank $r$, uniformly for all $r$ with $0\le r\le n-5\log_2n$;

\textup{(c)} for the intervals of $\GG^c$.
\end{theorem}

A Boolean lattice of rank $r$ is shellable, its M\"obius function is $(-1)^r$, and it has $\binom rk$ elements of rank $k$. So the
theorem says what almost all intervals look like. In particular, it answers Smith's question what proportion of the intervals
$[H,G]$ have $\mu(H,G)\ne0$ \cite[Question~5.1]{Smith}: almost all of them.

The probabilistic part of the proof is not new. In 1971 Korshunov \cite{Korshunov} proved that for almost all graphs $G$ with $n$
vertices most sets $A$ of vertices are determined by the isomorphism type of $G[A]$, the subgraph induced by $A$, separately for
every size $|A|\ge6\log_2n$. We add the step from sets of vertices to intervals, the count over graphs up to isomorphism, and part
(c).

Smith also conjectured, in the introduction of \cite{Smith}, that the proportion of the intervals that are shellable tends to $1$
as the rank increases. This is not a precise statement, since there are infinitely many intervals of every rank. The theorem
confirms it in two senses. It is true for all intervals with $|G|=n$ or $|G|\le n$ taken together, and most of these have a rank
near $n/2$. It is also true if we fix the rank $r$, or let it grow with $n$ as in (b), and let $n\to\infty$. But it is not true
if we fix the graph $H$. Smith proved that for some graphs $H$, for instance for $H=C_4$, and almost all graphs $G$ with $n$
vertices the interval $[H,G]$ is not shellable \cite[Corollary~2.8]{Smith}. Since $C_4$ is one of the eleven graphs with four
vertices, the proportion of shellable intervals does not tend to $1$ for $r=n-4$, and some condition of the kind of (b) is
necessary.

\begin{table}[ht]
\centering
\begin{tabular}{crrcc}
\toprule
$n$ & graphs $G$ & intervals $[H,G]$, $H\ne0$ & $\mu(H,G)=0$ & Boolean lattice\\
\midrule
$4$ & $11$ & $62$ & $29.0\%$ & $62.9\%$\\
$5$ & $34$ & $318$ & $28.6\%$ & $52.2\%$\\
$6$ & $156$ & $2458$ & $25.0\%$ & $45.8\%$\\
$7$ & $1044$ & $29774$ & $17.5\%$ & $42.1\%$\\
$8$ & $12346$ & $671477$ & $11.0\%$ & $41.4\%$\\
\bottomrule
\end{tabular}
\smallskip
\caption{The intervals $[H,G]$ of $\GG$ with $|G|=n$ and $H\ne0$, including those of rank $0$ and $1$. The last two columns give
the proportion of the intervals with $\mu(H,G)=0$ and of the Boolean lattices.}\label{tab:small}
\end{table}

The limit cannot be seen in small graphs, see Table~\ref{tab:small}. Smith counts the intervals of simple graphs with $|G|\le n$
and $\mu(H,G)=0$ for $n=4,5,6,7$ and gives the proportions $16.7\%$, $19.1\%$, $19.0\%$ and $14.2\%$ \cite[Section~5]{Smith}. Our
programs find $20$ of $81$, $111$ of $399$, $725$ of $2857$ and $5943$ of $32631$ intervals with $H\ne0$, that is, $24.7\%$,
$27.8\%$, $25.4\%$ and $18.2\%$. We do not know the reason for the difference. The theorem does not depend on these numbers.

\subsection*{M\"obius numbers}

The \emph{M\"obius function} $\mu$ of a poset assigns an integer to every pair $A\le B$. We have $\mu(A,A)=1$, and for $A<B$
the numbers $\mu(A,C)$ of all $C$ with $A\le C\le B$ have the sum $0$, which gives $\mu(A,B)$ as soon as the other numbers are
known. For example, the interval $[K_1,P_3]$ has the four elements $K_1$, $K_2$, $2K_1$ and $P_3$. The values of
$\mu(K_1,\cdot)$ at the first three are $1$, $-1$ and $-1$, so the value at $P_3$ is $1$. Two larger intervals are shown in
Figure~\ref{fig:intervals}. We put $\mu(A,B)=0$ if $A\not\le B$.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\draw[black!45] (-0.23,5.46)--(-2.07,4.34) (0,5.46)--(0,4.34) (0.23,5.46)--(2.07,4.34) (-2.3,4.06)--(-2.3,2.94) (-2.07,4.06)--(-0.23,2.94) (-0.23,4.06)--(-2.07,2.94);
\draw[black!45] (0,4.06)--(0,2.94) (0.23,4.06)--(2.07,2.94) (2.07,4.06)--(0.23,2.94) (-2.19,2.66)--(-1.31,1.54) (-1.95,2.66)--(0.93,1.51) (-0.12,2.66)--(-1.08,1.54);
\draw[black!45] (0.12,2.66)--(1.08,1.54) (2.19,2.66)--(1.31,1.54) (-1.08,1.26)--(-0.12,0.14) (1.08,1.26)--(0.12,0.14) (7.98,5.41)--(6.32,4.39) (8.3,5.12)--(8.3,4.66);
\draw[black!45] (8.62,5.41)--(10.28,4.39) (6.32,4.01)--(8,2.98) (8.3,3.74)--(8.3,3.12) (7.98,4.01)--(6.32,2.99) (8.62,4.01)--(10.37,2.94) (10.28,4.01)--(8.6,2.98);
\draw[black!45] (10.6,3.74)--(10.6,2.94) (8.03,2.48)--(7.22,1.54) (8.57,2.48)--(9.38,1.54) (6.24,2.49)--(6.99,1.54) (10.25,2.66)--(7.37,1.51) (10.49,2.66)--(9.61,1.54);
\draw[black!45] (7.22,1.26)--(8.18,0.14) (9.38,1.26)--(8.42,0.14);
\draw[thick] (-0.6,5.6)--(-0.3,5.6) (-0.3,5.6)--(0,5.6) (0,5.6)--(0.3,5.6) (0.3,5.6)--(0.6,5.6) (-2.75,4.2)--(-2.45,4.2) (-2.45,4.2)--(-2.15,4.2);
\draw[thick] (-2.15,4.2)--(-1.85,4.2) (-0.45,4.2)--(-0.15,4.2) (-0.15,4.2)--(0.15,4.2) (1.85,4.2)--(2.15,4.2) (2.45,4.2)--(2.75,4.2) (-2.6,2.8)--(-2.3,2.8);
\draw[thick] (-2.3,2.8)--(-2,2.8) (-0.3,2.8)--(0,2.8) (-1.35,1.4)--(-1.05,1.4) (8.3,5.94)--(8.1,5.68) (8.3,5.94)--(8.5,5.68) (8.1,5.68)--(8.5,5.68);
\draw[thick] (8.1,5.68)--(8.1,5.28) (8.5,5.68)--(8.5,5.28) (8.1,5.28)--(8.5,5.28) (5.8,4.4)--(6.2,4.4) (5.8,4.4)--(5.8,4) (6.2,4.4)--(6.2,4);
\draw[thick] (5.8,4)--(6.2,4) (8.3,4.52)--(8.1,4.26) (8.3,4.52)--(8.5,4.26) (8.1,4.26)--(8.5,4.26) (8.1,4.26)--(8.1,3.88) (10.8,3.88)--(10.4,3.88);
\draw[thick] (10.4,3.88)--(10.4,4.26) (10.4,4.26)--(10.6,4.52) (6,2.97)--(5.8,2.67) (6,2.97)--(6.2,2.67) (5.8,2.67)--(6.2,2.67) (8.48,2.62)--(8.12,2.62);
\draw[thick] (8.12,2.62)--(8.12,2.98) (10.3,2.8)--(10.6,2.8) (6.95,1.4)--(7.25,1.4);
\foreach \p in {(-0.6,5.6),(-0.3,5.6),(0,5.6),(0.3,5.6),(0.6,5.6),(-2.75,4.2),(-2.45,4.2),(-2.15,4.2),(-1.85,4.2)} \fill \p circle (1.5pt);
\foreach \p in {(-0.45,4.2),(-0.15,4.2),(0.15,4.2),(0.45,4.2),(1.85,4.2),(2.15,4.2),(2.45,4.2),(2.75,4.2),(-2.6,2.8)} \fill \p circle (1.5pt);
\foreach \p in {(-2.3,2.8),(-2,2.8),(-0.3,2.8),(0,2.8),(0.3,2.8),(2,2.8),(2.3,2.8),(2.6,2.8),(-1.35,1.4)} \fill \p circle (1.5pt);
\foreach \p in {(-1.05,1.4),(1.05,1.4),(1.35,1.4),(0,0),(8.3,5.94),(8.1,5.68),(8.5,5.68),(8.1,5.28),(8.5,5.28)} \fill \p circle (1.5pt);
\foreach \p in {(5.8,4.4),(6.2,4.4),(5.8,4),(6.2,4),(8.3,4.52),(8.1,4.26),(8.5,4.26),(8.1,3.88),(10.8,3.88)} \fill \p circle (1.5pt);
\foreach \p in {(10.4,3.88),(10.4,4.26),(10.6,4.52),(6,2.97),(5.8,2.67),(6.2,2.67),(8.48,2.62),(8.12,2.62),(8.12,2.98)} \fill \p circle (1.5pt);
\foreach \p in {(10.3,2.8),(10.6,2.8),(10.9,2.8),(6.95,1.4),(7.25,1.4),(9.35,1.4),(9.65,1.4),(8.3,0)} \fill \p circle (1.5pt);
\node[right] at (0.63,5.6) {\small $1$};
\node[left] at (-2.78,4.2) {\small $-1$};
\node[right] at (0.48,4.2) {\small $-1$};
\node[right] at (2.78,4.2) {\small $0$};
\node[left] at (-2.63,2.8) {\small $1$};
\node[right] at (0.33,2.8) {\small $1$};
\node[right] at (2.63,2.8) {\small $0$};
\node[left] at (-1.38,1.4) {\small $-1$};
\node[right] at (1.38,1.4) {\small $-1$};
\node[right] at (0.03,0) {\small $1$};
\node[right] at (8.53,5.6) {\small $1$};
\node[left] at (5.77,4.2) {\small $0$};
\node[right] at (8.53,4.2) {\small $-1$};
\node[right] at (10.83,4.2) {\small $-1$};
\node[left] at (5.77,2.8) {\small $0$};
\node[right] at (8.51,2.8) {\small $1$};
\node[right] at (10.93,2.8) {\small $1$};
\node[left] at (6.92,1.4) {\small $-1$};
\node[right] at (9.68,1.4) {\small $-1$};
\node[right] at (8.33,0) {\small $1$};
\end{tikzpicture}
\caption{The intervals $[K_1,P_5]$ and $[K_1,X]$, where $X$ is the house, with the values of $\mu(K_1,\cdot)$. (The second one
is Figure~3.1 of \cite{Smith}. In the arXiv version the triangle is missing there, and the two values $-1$ in the second row are
printed as $1$.)}\label{fig:intervals}
\end{figure}

Let $\Cat_n=\frac1{n+1}\binom{2n}n$ be the Catalan numbers, and for $0\le k\le n$ let
\[
  T(n,k)=\frac1{k+1}\binom{n+k}n\binom nk .
\]
This is the triangle A088617 in \cite{OEIS} with the rows $1$; $1,1$; $1,3,2$; $1,6,10,5$; $1,10,30,35,14$ and so on. The sums
of its rows are the Schr\"oder numbers $1$, $2$, $6$, $22$, $90$, and $T(n,n)=\Cat_n$. The \emph{house} is the graph at the top
of Figure~\ref{fig:intervals} on the right, a cycle $C_4$ with a fifth vertex that is joined to two neighboring vertices of the
cycle. Smith proved that $\mu(nK_1,nP_5)=\Cat_n$, and that $\mu(nK_1,xP_4+yP_3)=(-1)^x\binom ny$ if $x+y=n$
\cite[Propositions~4.13 and~4.14]{Smith}, both with discrete Morse theory. Computations led to the following statements.

\begin{conjecture}[Smith {\cite[Conjectures~4.16 and~4.17]{Smith}}]\label{conj:mu}
\textup{(a)} If $x+y=n$, then $\mu(nK_1,xP_5+yP_4)=(-1)^yT(n,x)$.

\textup{(b)} If $X$ is the house, then $\mu(nK_1,nX)=\Cat_n$ for all $n\ge1$.
\end{conjecture}

For disjoint unions of paths the order is the refinement order of partitions of integers. Replace every component $P_a$ by a part
$a+1$. Then $H\le G$ if and only if the parts of $H$ and a suitable number of parts $1$ form a refinement of the partition that
belongs to $G$. So the number in (a) is the M\"obius number of the interval from $(2^n,1^{4x+3y})$ to $(6^x,5^y)$ in the poset of
partitions of $6x+5y$, ordered by refinement. Ziegler \cite{Ziegler} showed that the M\"obius function of these posets does not
alternate in sign in general (quoted from the abstract).

We need names for some small graphs. The \emph{claw} is $K_{1,3}$. The \emph{paw} $W$ is a triangle with a fourth vertex that is
joined to one vertex of the triangle, and $K_4^-$ is $K_4$ without an edge. We say that $X$ \emph{contains} $H$ if $H\le X$.

\begin{theorem}\label{thm:main}
Let $X$ be a connected graph with five vertices that does not contain the claw, but contains at least one of the graphs $P_4$
and $W$. Let $D_1,\dots,D_a$ be those of these two graphs that it contains, so that $a\in\{1,2\}$. Put $b=1$ if $X$ contains
$P_3+K_1$, and $b=0$ if not. Let $Y$ be the power series in the variables $d_1,\dots,d_a,x$ with coefficients in $\ZZ[t]$ and
constant term $1$ for which
\begin{equation}\label{eq:Y}
  (Y-t)(1-txY)^{a+b-1}=(1-t)\prod_{i=1}^a(1-td_iY).
\end{equation}
Then, for all $n,i,j,k,l_1,\dots,l_a,m\ge0$, the number
\[
  \mu(nK_1,\;iK_1+jK_2+kP_3+l_1D_1+\dots+l_aD_a+mX)
\]
is the coefficient of $t^nu^iv^jc^kd_1^{l_1}\cdots d_a^{l_a}x^m$ in the series
\begin{equation}\label{eq:F}
  F=\frac{1-u}{1-tu}\,(1-tv)\,\frac{(1-t^2c)\,Y}{1-tcY}.
\end{equation}
If one of the graphs $K_3$, $K_4$, $C_4$, $K_4^-$ is a component of $G$, then $\mu(nK_1,G)=0$ for all $n$.
\end{theorem}

Since $d_i$ and $x$ occur in \eqref{eq:Y} only in products with $Y$, the equation determines the coefficients of $Y$ one degree
after the other. The theorem covers all graphs whose components are induced subgraphs of $X$, because $K_3$, $K_4$, $C_4$ and
$K_4^-$ are the only possible components that do not occur in \eqref{eq:F}. The path $P_5$ contains $P_4$ and $P_3+K_1$, but not
$W$, so $a=b=1$. The house contains $P_4$ and $W$, but not $P_3+K_1$, so $a=2$ and $b=0$. For graphs without components $W$ we
get the same equation in both cases, and this explains Conjecture~\ref{conj:mu}(b).

\begin{corollary}\label{cor:mu}
Conjecture~\ref{conj:mu} is true. If $X$ is $P_5$ or the house, then moreover $\mu(nK_1,mX)=(-1)^{n-m}T(m,2m-n)$ for
$m\le n\le2m$, and $\mu(nK_1,mX)=0$ for all other $n$.
\end{corollary}

\begin{theorem}\label{thm:five}
Let $X$ be a connected graph with five vertices, and let $s$ be the number of graphs among $P_4$, $W$ and $P_3+K_1$ that it
contains. Then for all $n\ge1$
\[
  \mu(nK_1,nX)=0\ \text{ if } s\le1,\qquad \mu(nK_1,nX)=\Cat_n\ \text{ if } s=2,\qquad
  \mu(nK_1,nX)=\frac1{n+1}\binom{3n+1}n\ \text{ if } s=3 .
\]
\end{theorem}

There are $21$ connected graphs with five vertices. Figure~\ref{fig:five} shows the eight with $s=2$ and the bull, the only one
with $s=3$. The numbers for the bull are $2$, $7$, $30$, $143$, $728$ and so on, the sequence A006013 in \cite{OEIS}. If $G$ has
no isolated vertices and more than $n$ components, then $\mu(nK_1,G)=0$ by Lemma~\ref{lem:divisible} below. So $n$ is the
smallest number $r$ for which $\mu(rK_1,nX)$ can be different from $0$.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\draw[thick] (-0.5,0.35)--(-0.25,-0.15) (-0.25,-0.15)--(0,0.35) (0,0.35)--(0.25,-0.15) (0.25,-0.15)--(0.5,0.35) (1.75,0.1)--(1.4,0.45) (1.75,0.1)--(2.1,0.45);
\draw[thick] (1.75,0.1)--(1.75,-0.2) (1.75,-0.2)--(1.75,-0.5) (3.7,0)--(3.7,0.4) (3.7,0.4)--(3.3,0.4) (3.3,0.4)--(3.3,0) (3.3,0)--(3.7,0);
\draw[thick] (3.7,0)--(3.7,-0.45) (5.25,0)--(5.25,0.5) (5.25,0)--(4.87,0.25) (5.25,0)--(5.63,0.25) (5.25,0.5)--(4.87,0.25) (5.25,0.5)--(5.63,0.25);
\draw[thick] (5.25,0)--(5.25,-0.45) (7,0.5)--(6.76,0.18) (7,0.5)--(7.24,0.18) (6.76,0.18)--(7.24,0.18) (6.76,0.18)--(6.76,-0.32) (7.24,0.18)--(7.24,-0.32);
\draw[thick] (6.76,-0.32)--(7.24,-0.32) (8.27,0.12)--(8.57,0.42) (8.57,0.42)--(8.93,0.42) (8.93,0.42)--(9.23,0.12) (8.75,-0.4)--(8.27,0.12) (8.75,-0.4)--(8.57,0.42);
\draw[thick] (8.75,-0.4)--(8.93,0.42) (8.75,-0.4)--(9.23,0.12) (10.2,0.22)--(10.8,0.22) (10.2,0.22)--(10.5,-0.06) (10.2,0.22)--(10.5,0.5) (10.8,0.22)--(10.5,-0.06);
\draw[thick] (10.8,0.22)--(10.5,0.5) (10.5,-0.06)--(10.5,-0.45) (12,0.5)--(12.5,0.5) (12.5,0.5)--(12.25,0.15) (12,0.5)--(12.25,0.15) (12.25,0.15)--(12.25,-0.17);
\draw[thick] (12.25,-0.17)--(12.25,-0.48) (13.78,0.02)--(14.22,0.02) (14.22,0.02)--(14,-0.36) (13.78,0.02)--(14,-0.36) (13.78,0.02)--(13.58,0.42) (14.22,0.02)--(14.42,0.42);
\foreach \p in {(-0.5,0.35),(-0.25,-0.15),(0,0.35),(0.25,-0.15),(0.5,0.35),(1.75,0.1),(1.4,0.45),(2.1,0.45),(1.75,-0.2)} \fill \p circle (1.5pt);
\foreach \p in {(1.75,-0.5),(3.7,0),(3.7,0.4),(3.3,0.4),(3.3,0),(3.7,-0.45),(5.25,0),(5.25,0.5),(4.87,0.25)} \fill \p circle (1.5pt);
\foreach \p in {(5.63,0.25),(5.25,-0.45),(7,0.5),(6.76,0.18),(7.24,0.18),(6.76,-0.32),(7.24,-0.32),(8.27,0.12),(8.57,0.42)} \fill \p circle (1.5pt);
\foreach \p in {(8.93,0.42),(9.23,0.12),(8.75,-0.4),(10.2,0.22),(10.8,0.22),(10.5,-0.06),(10.5,0.5),(10.5,-0.45),(12,0.5)} \fill \p circle (1.5pt);
\foreach \p in {(12.5,0.5),(12.25,0.15),(12.25,-0.17),(12.25,-0.48),(13.78,0.02),(14.22,0.02),(14,-0.36),(13.58,0.42),(14.42,0.42)} \fill \p circle (1.5pt);
\node[below] at (0,-0.6) {\small $P_5$};
\node[below] at (1.75,-0.6) {\small fork};
\node[below] at (3.5,-0.6) {\small banner};
\node[below] at (5.25,-0.6) {\small dart};
\node[below] at (7,-0.6) {\small house};
\node[below] at (8.75,-0.6) {\small gem};
\node[below] at (10.5,-0.6) {\small kite};
\node[below] at (12.25,-0.6) {\small tadpole};
\node[below] at (14,-0.6) {\small bull};
\end{tikzpicture}
\caption{The connected graphs $X$ with five vertices for which $\mu(nK_1,nX)\ne0$. It is $\Cat_n$ for the first eight graphs and
$\frac1{n+1}\binom{3n+1}n$ for the bull.}\label{fig:five}
\end{figure}

\subsection*{Level numbers}

The \emph{level numbers} of an interval $[H,G]$ are the numbers of graphs with $k$ vertices in it, for $k=|H|,|H|+1,\dots,|G|$. The
interval is \emph{unimodal} if they first weakly increase and then weakly decrease. By Theorem~\ref{thm:almost} this is true for
almost all intervals.

\begin{conjecture}[{Goldberg \cite[p.~121]{Vizing} for the intervals $[K_1,G]$ of $\GG$, Smith
\cite[Conjecture~5.2]{Smith}}]\label{conj:uni}
All intervals of $\GG$ and of $\GG^c$ are unimodal.
\end{conjecture}

For the intervals $[K_1,G]$ of $\GG$ the question is much older. Vizing \cite[p.~121]{Vizing} reported in 1968 that Goldberg
conjectured the following: the number $\nu_k(G)$ of induced subgraphs of $G$ with $k$ vertices, up to isomorphism, consists of two
monotone pieces as a function of $k$. In 1986 Pouzet and Rosenberg \cite[p.~367]{PR} asked the same question for all finite
relational structures (see \cite[Section~2]{Vatter}). Half of the conjecture is true for every graph: the numbers $\nu_k(G)$ weakly
increase up to the middle, by a result of Pouzet and Rosenberg \cite[Corollary~2.11]{PR} on relational structures, which was stated
for graphs by Mnukhin and Siemons \cite[Theorem~1.3]{MS}. For almost all graphs $G$ with $n$ vertices the other half is true as
well, because Korshunov \cite[Corollary~2]{Korshunov} proved that $\nu_k(G)>\nu_{k+1}(G)$ for $n/2\le k<n$. But it is not true for
all graphs. If we describe disjoint unions of complete graphs by the orders of their components, then $\le$ becomes the containment
order of partitions (for the complements of these graphs this is in the proof of \cite[Theorem~6]{LW}). Stanton
\cite[Section~2]{Stanton} found in 1990 that
$(8,8,4,4)$ contains $31$, $30$ and $31$ partitions of $14$, $15$ and $16$, and Vatter \cite[Section~2]{Vatter} noted in 2026 that
the graph $2K_8+2K_4$ therefore has the same numbers of induced subgraphs. Smith's conjecture is not mentioned there. The
complement of this graph and all induced subgraphs of the complement with more than eight vertices are connected, so the example
also settles the case of $\GG^c$. These graphs have $24$ vertices. We give the smallest examples.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\draw[thick] (-0.75,0.75)--(-0.75,-0.75) (-0.75,0.75)--(-2.25,0.75) (-0.75,0.75)--(-2.25,-0.75) (-0.75,-0.75)--(-2.25,0.75) (-0.75,-0.75)--(-2.25,-0.75) (-2.25,0.75)--(-2.25,-0.75);
\draw[thick] (0.75,0.75)--(0.75,-0.75) (0.75,0.75)--(2.25,0.75) (0.75,0.75)--(2.25,-0.75) (0.75,-0.75)--(2.25,0.75) (0.75,-0.75)--(2.25,-0.75) (2.25,0.75)--(2.25,-0.75);
\draw[thick] (-0.75,0.75)--(0.75,0.75) (-0.75,-0.75)--(0.75,-0.75) (7.2,1.05)--(8.11,0.53) (8.11,0.53)--(8.11,-0.53) (8.11,-0.53)--(7.2,-1.05) (7.2,-1.05)--(6.29,-0.53);
\draw[thick] (6.29,-0.53)--(6.29,0.53) (6.29,0.53)--(7.2,1.05) (7.2,0)--(7.2,1.05) (7.2,0)--(8.11,-0.53) (7.2,0)--(6.29,-0.53);
\foreach \p in {(-0.75,0.75),(-0.75,-0.75),(-2.25,0.75),(-2.25,-0.75),(0.75,0.75),(0.75,-0.75),(2.25,0.75),(2.25,-0.75),(7.2,1.05)} \fill \p circle (1.5pt);
\foreach \p in {(8.11,0.53),(8.11,-0.53),(7.2,-1.05),(6.29,-0.53),(6.29,0.53),(7.2,0)} \fill \p circle (1.5pt);
\node[above] at (-0.75,0.75) {\small $a_1$};
\node[below] at (-0.75,-0.75) {\small $a_2$};
\node[above] at (-2.25,0.75) {\small $a_3$};
\node[below] at (-2.25,-0.75) {\small $a_4$};
\node[above] at (0.75,0.75) {\small $b_1$};
\node[below] at (0.75,-0.75) {\small $b_2$};
\node[above] at (2.25,0.75) {\small $b_3$};
\node[below] at (2.25,-0.75) {\small $b_4$};
\node[above] at (7.2,1.05) {\small $v_1$};
\node[right] at (8.11,0.53) {\small $v_2$};
\node[right] at (8.11,-0.53) {\small $v_3$};
\node[below] at (7.2,-1.05) {\small $v_4$};
\node[left] at (6.29,-0.53) {\small $v_5$};
\node[left] at (6.29,0.53) {\small $v_6$};
\node[below] at (7.2,0) {\small $z$};
\end{tikzpicture}
\caption{The graphs $Q$ and $R$ of Theorem~\ref{thm:uni}.}\label{fig:uni}
\end{figure}

\begin{theorem}\label{thm:uni}
\textup{(a)} Let $Q$ be the graph with eight vertices that consists of two disjoint copies of $K_4$ and two edges between them
without a common vertex. The interval $[K_1,Q]$ of $\GG$ has the level numbers $1,2,3,6,5,6,2,1$.

\textup{(b)} Let $R$ be the graph with seven vertices that arises from the graph of the cube by deleting a vertex. The interval
$[K_1,R]$ of $\GG^c$ has the level numbers $1,1,1,3,2,3,1$.

\textup{(c)} All intervals $[H,G]$ of $\GG$ with $|G|\le7$ and all intervals $[H,G]$ of $\GG^c$ with $|G|\le6$ are unimodal.
\end{theorem}

The proofs of (a) and (b) in Section~\ref{sec:levels} do not need a computer. Part (c) is the result of a computation, which also
shows the following.
The graph $Q$ and its complement are the only graphs with eight vertices at the top of an interval of $\GG$ that is not unimodal,
and $R$ and $Q-a_3$ are the only graphs with seven vertices at the top of such an interval of $\GG^c$. The interval $[K_1,Q]$ of
$\GG^c$ has the level numbers $1,1,2,4,3,4,2,1$, so $Q$ is a counterexample in both posets.

\subsection*{The idea of the proofs}

For Theorem~\ref{thm:almost} we show that in a random graph $G$ most sets $A$ of vertices determine all their vertices: the
identity is the only embedding of the induced subgraph $G[A]$ into $G$, and the other vertices have different neighbors in $A$.
Then the graphs between $G[A]$ and $G$ are exactly the graphs $G[B]$ with $A\subseteq B$ (Section~\ref{sec:almost}).

For the M\"obius numbers we collect the numbers $\mu(nK_1,G)$ for all $n$ in the polynomial $f(G)=\sum_n\mu(nK_1,G)t^n$. The sum of
$f(H)$ over all $H\le G$ is $0$ if $G$ has an edge. An induced subgraph $H$ of $G$ is a way to distribute the components of $H$ to
the components of $G$, and in this sum the components $K_1$ and $K_2$ of $H$ can be summed out, because the sums telescope
(Section~\ref{sec:small}). In the situation of Theorem~\ref{thm:main} the components $P_3$ telescope too. What remains is a sum
over the integral points of a cone, and its generating function is a product of geometric series and of one factor that vanishes
because of \eqref{eq:Y} (Section~\ref{sec:proof}). The lowest coefficients of $f(G)$ belong to the limit $t\to0$ of
\eqref{eq:Y}. They give Conjecture~\ref{conj:mu} (Section~\ref{sec:numbers}), and for graphs with a claw we consider only them
(Section~\ref{sec:claw}).

\section{Almost all intervals are Boolean lattices}\label{sec:almost}

Let $G$ be a graph with the vertex set $V=\{1,\dots,n\}$. For $B\subseteq V$ let $G[B]$ be the subgraph that is induced by $B$. An
\emph{embedding} of $B$ is an injective map $\psi:B\to V$ such that for all $x,y\in B$ the vertices $\psi(x)$ and $\psi(y)$ are
adjacent if and only if $x$ and $y$ are adjacent. We call a set $A\subseteq V$ \emph{good} for $G$ if

(i) the identity is the only embedding of $A$, and

(ii) different vertices in $V\setminus A$ have different sets of neighbors in $A$.

\begin{lemma}\label{lem:good}
If $A$ is good for $G$, then $B\mapsto G[B]$ is an isomorphism from the set of all $B$ with $A\subseteq B\subseteq V$, ordered by
inclusion, to the interval $[G[A],G]$. So this interval is a Boolean lattice of rank $n-|A|$. If $A$ and $A'$ are good for $G$ and
$G[A]$ and $G[A']$ are isomorphic, then $A=A'$.
\end{lemma}

\begin{proof}
Let $A\subseteq B$, and let $\psi$ be an embedding of $B$. By (i) it is the identity on $A$. So it maps a vertex $b\in B\setminus A$
to a vertex outside $A$ with the same neighbors in $A$, and by (ii) this vertex is $b$. Hence the identity is the only embedding of
$B$. Let $F\in[G[A],G]$. Then $F=G[C]$ for some $C\subseteq V$, and $G[A]\le G[C]$ gives an embedding of $A$ with values in $C$. It
is the identity, so $A\subseteq C$. This shows that the map is surjective. If $A\subseteq B\cap B'$ and $G[B]\le G[B']$, then there
is an embedding of $B$ with values in $B'$. It is the identity, so $B\subseteq B'$. The converse is clear, and so the map is an
isomorphism. Finally, an isomorphism from $G[A]$ to $G[A']$ is an embedding of $A$, so it is the identity, and $A=A'$.
\end{proof}

\begin{lemma}\label{lem:random}
Let $G$ be a random graph with the vertex set $V$, in which every pair of vertices is an edge with probability $\frac12$,
independently of the other pairs. If $A\subseteq V$ has $m$ elements, then the expected number of embeddings of $A$ that are not the
identity is at most $\sum_{j\ge1}\bigl(mn\,2^{-(m-2)/4}\bigr)^j$.
\end{lemma}

\begin{proof}
Let $\psi:A\to V$ be an injective map, and let $M$ be the set of all $a\in A$ with $\psi(a)\ne a$. Let $j=|M|\ge1$. For a pair
$e=\{a,b\}\subseteq A$ let $\psi(e)=\{\psi(a),\psi(b)\}$. Then $\psi$ is an embedding if and only if for every $e$ both $e$ and
$\psi(e)$ are edges or both are not. We draw an arrow from $e$ to $\psi(e)$ for every $e$ in the set $P$ of all pairs with
$\psi(e)\ne e$. Since $\psi$ is injective, at most one arrow begins and at most one arrow ends at every pair of vertices. So the
arrows form disjoint paths and cycles, and every cycle has at least two arrows. In a path with $\ell$ arrows, $\ell+1$ pairs have to
be all edges or all not, and this has probability $2^{-\ell}$. In a cycle with $\ell$ arrows these are $\ell$ pairs, and the
probability is $2^{-(\ell-1)}\le2^{-\ell/2}$. Different paths and cycles are independent. So $\psi$ is an embedding with
probability at most $2^{-|P|/2}$.

There are $j(m-j)+\frac{j(j-1)}2$ pairs $e\subseteq A$ that contain an element of $M$. If $\psi(e)=e$ for such a pair, then $\psi$
exchanges its two elements. So there are at most $\frac j2$ pairs of this kind, and since $j\le m$,
\[
  |P|\ge j(m-j)+\frac{j(j-1)}2-\frac j2=j\Bigl(m-\frac j2-1\Bigr)\ge\frac{j(m-2)}2 .
\]
There are at most $\binom mjn^j\le(mn)^j$ maps $\psi$ with $|M|=j$. This gives the bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:almost}]
Let $m\ge5\log_2n$ and $n\ge3$. Since $m2^{-m/4}$ decreases for $m\ge6$, the number $mn\,2^{-(m-2)/4}$ is at most
$5\sqrt2\,n^{-1/4}\log_2n$, which tends to $0$. So by Lemma~\ref{lem:random} the expected number of embeddings different from the
identity tends to $0$, uniformly for all sets $A$ with at least $5\log_2n$ elements. Condition (ii) is violated for such a set with
probability at most $n^22^{-m}\le n^{-3}$. Hence there are numbers $\delta_n\to0$ such that every such set is good for $G$ with
probability at least $1-\delta_n$. For $A=V$ the embeddings are the automorphisms of $G$. So we may also assume that the expected
value of $|\Aut G|-1$ is at most $\delta_n$.

Let $a(G)$ be the number of sets with at least $5\log_2n$ elements that are good for $G$, and let $\EE$ denote the expected value for
the random graph $G$. The proportion of the sets $A\subseteq V$ with fewer than $5\log_2n$ elements tends to $0$. So there are
numbers $\varepsilon_n\to0$ with $\EE(2^n-a(G))\le\varepsilon_n2^n$.

There are $n!/|\Aut G|$ graphs with the vertex set $V$ that are isomorphic to $G$. So for every function $\varphi$ of graphs the
sum of $\varphi(G)$ over all graphs with $n$ vertices up to isomorphism is $\gamma\,\EE(|\Aut G|\,\varphi(G))$ with
$\gamma=2^{\binom n2}/n!$. For every $G$ there are at most $2^n$ intervals $[H,G]$, and by Lemma~\ref{lem:good} at least $a(G)$ of
them are Boolean lattices. So the number of intervals $[H,G]$ with $|G|=n$ that are not Boolean lattices is at most
\[
  \gamma\,\EE\bigl(|\Aut G|\,(2^n-a(G))\bigr)\le\gamma\,\EE\bigl(2^n-a(G)\bigr)+\gamma\,2^n\,\EE\bigl(|\Aut G|-1\bigr)
  \le\gamma\,2^n(\varepsilon_n+\delta_n),
\]
and at least $\gamma\,\EE(a(G))\ge\gamma\,2^n(1-\varepsilon_n)$ of these intervals are Boolean lattices. This proves the first
statement.

(a) If $q_k$ is the number of intervals with $|G|=k$ and $q_k'$ the number of those that are not Boolean lattices, then
$q_k'/q_k\to0$ and $q_k\to\infty$. So $(q_1'+\dots+q_n')/(q_1+\dots+q_n)\to0$.

(b) Here we use only the sets $A$ with $n-r\ge5\log_2n$ elements. There are $\binom nr$ of them. We replace $2^n$ by $\binom nr$ and
$\varepsilon_n$ by $\delta_n$ in the argument above. The bounds do not depend on $r$.

(c) We call a good set $A$ \emph{very good} if $G[A]$ is connected and every vertex outside $A$ has a neighbor in $A$. Then $G[B]$
is connected for all $B\supseteq A$, and so $[G[A],G]$ is the same interval in $\GG^c$ as in $\GG$. For $|A|=m\ge5\log_2n$ the graph
$G[A]$ is not connected with probability at most $\sum_{1\le i\le m/2}\binom mi2^{-i(m-i)}\le\sum_{i\ge1}(m2^{-m/2})^i$, and some
vertex outside $A$ has no neighbor in $A$ with probability at most $n2^{-m}$. Both bounds tend to $0$. So we can count very good sets
instead of good sets.
\end{proof}

Korshunov \cite[Lemma on p.~265]{Korshunov} proved that for large $n$ and $6\log_2n\le k\le n$ the expected number of sets
$A\subseteq V$ with $k$ elements for which there is another set $A'$ with $G[A']\cong G[A]$ is less than $3nk2^{-k}\binom nk$. So
almost all graphs have $(1+o(1))2^n$ induced subgraphs that are pairwise not isomorphic \cite[Corollary~1]{Korshunov}. Erd\H os and
Koml\'os \cite[Theorem~2]{EK} found this independently, with more than $2^n-2^{(1/2+\varepsilon)n}$ such subgraphs for every
$\varepsilon>0$, and Krivelevich and Zhukovskii \cite[Theorem~1]{KZ} studied this number for random graphs with other edge
probabilities. M\"uller \cite[Corollary~1]{Muller} proved that in almost all graphs with $n$ vertices the induced subgraphs with at
least $(1+\varepsilon)\frac n2$ vertices have no automorphisms except the identity and are pairwise not isomorphic. Together with
the theorem of Erd\H os and R\'enyi \cite{ER} that almost all graphs have no automorphism except the identity, Korshunov's lemma
also shows that most sets $A$ satisfy condition (i). The bound of Lemma~\ref{lem:random} is weaker than Korshunov's, but it includes
the automorphisms and has a short proof. In a sample of $20$ random graphs
with $n$ vertices and one random set of vertices in each of them, $6$, $17$ and $20$ of the sets were good for $n=20$, $30$ and $40$.

\section{Small components}\label{sec:small}

For a graph $G$ let $f(G)=\sum_{n\ge0}\mu(nK_1,G)t^n$. This is a polynomial, because $nK_1\le G$ for finitely many $n$ only. For
every $n$ the sum of $\mu(nK_1,H)$ over all $H\le G$ is $1$ if $G=nK_1$, and $0$ otherwise. Hence
\begin{equation}\label{eq:sum}
  \sum_{H\le G}f(H)=\tau(G),\qquad\text{where }\tau(nK_1)=t^n,\text{ and }\tau(G)=0\text{ if $G$ has an edge.}
\end{equation}
These equations determine $f(G)$ recursively. For instance, $f(0)=1$, $f(K_1)=t-1$ and $f(K_2)=-t$.

Every component of an induced subgraph $H$ of $G$ lies in one component of $G$. So $H\le G$ if and only if the components of $H$
can be distributed to the components of $G$ in such a way that for every component $Z$ of $G$ the union of those that are given
to $Z$ is an induced subgraph of $Z$. We call this a \emph{placement} of $H$ in $G$, and we say that $Z$ \emph{holds} what is
given to it. A component of $G$ that holds nothing is \emph{empty}. For $H\le G$ let $\kappa(G;H)$ be the largest $j$ with
$H+jK_1\le G$.

\begin{lemma}\label{lem:vertices}
If $G$ has no isolated vertices and $j\ge1$, then $f(G+jK_1)=(t^j-t^{j-1})f(G)$. For every graph $G$ we have
\begin{equation}\label{eq:kappa}
  \sum_Ht^{\kappa(G;H)}f(H)=\tau(G),
\end{equation}
where $H$ runs through the graphs $H\le G$ without isolated vertices.
\end{lemma}

\begin{proof}
Let $h(G+jK_1)=(t^j-t^{j-1})f(G)$ and $h(G)=f(G)$ for all graphs $G$ without isolated vertices and all $j\ge1$. If $H\le G$ has no
isolated vertices, then $H+jK_1\le G$ if and only if $j\le\kappa=\kappa(G;H)$, and
$1+(t-1)+(t^2-t)+\dots+(t^\kappa-t^{\kappa-1})=t^\kappa$. So the left side of \eqref{eq:kappa} is $S(G)=\sum_{H\le G}h(H)$. We
show by induction on the number of vertices that $f(G)=h(G)$. Then \eqref{eq:kappa} is \eqref{eq:sum}. There is nothing to show
if $G$ has no isolated vertices. Let $G=G'+K_1$. The component $K_1$ of $G$ can only hold one $K_1$. So for graphs $H$ without
isolated vertices $H\le G$ is the same as $H\le G'$, and $\kappa(G;H)=\kappa(G';H)+1$. Hence $S(G)=tS(G')$. By induction
$S(G')=\tau(G')$, so $S(G)=t\tau(G')=\tau(G)$. Thus the sums of $h(H)$ and of $f(H)$ over all $H\le G$ are equal. By induction
the terms for $H<G$ are equal too, and so $f(G)=h(G)$.
\end{proof}

\begin{lemma}\label{lem:edges}
If $K_2$ is not a component of $G$, then $f(G+K_2)=-tf(G)$, and $f(G+jK_2)=0$ for $j\ge2$. For every graph $G$ we have
\begin{equation}\label{eq:beta}
  \sum_H\beta(G;H)f(H)=\tau(G),
\end{equation}
where $H$ runs through the graphs $H\le G$ without components $K_1$ and $K_2$, and
\[
  \beta(G;H)=t^{\kappa(G;H)}-t^{\kappa(G;H+K_2)+1}\ \text{ if $H+K_2\le G$},\qquad
  \beta(G;H)=t^{\kappa(G;H)}\ \text{ if not.}
\]
In the first case we have
\begin{equation}\label{eq:replace}
  \kappa(G;H+K_2)\le\kappa(G;H)-1 .
\end{equation}
\end{lemma}

\begin{proof}
In a placement we can replace $K_2$ by $K_1$, and this gives \eqref{eq:replace}. By Lemma~\ref{lem:vertices} it is enough to prove
the formulas for $f$ if $G$ has no isolated vertices. Let $h$ be the function on the graphs without isolated vertices that is
defined by these formulas: $h(G+K_2)=-tf(G)$, $h(G+jK_2)=0$ and $h(G)=f(G)$ if $G$ has no components $K_1$ and $K_2$ and
$j\ge2$. If we put $h$ for $f$ in the left side of \eqref{eq:kappa} and collect the terms for $H$ and $H+K_2$, we get the left
side of \eqref{eq:beta}. So it remains to show that $f=h$, and we use induction again. Let $G=G'+K_2$. The component $K_2$ of $G$
can hold one $K_1$ or one $K_2$. So the graphs $H$ in \eqref{eq:beta} satisfy $H\le G'$, $\kappa(G;H)=\kappa(G';H)+1$, and
$H+K_2\le G$ with $\kappa(G;H+K_2)\ge\kappa(G';H)=\kappa(G;H)-1$. By \eqref{eq:replace} this is an equality, and $\beta(G;H)=0$.
So the left side of \eqref{eq:beta} is $0=\tau(G)$, which means that \eqref{eq:kappa} is also true for $G$ if we put $h$ for $f$.
By induction the terms of the two sums for $H<G$ agree, and $\kappa(G;G)=0$. Hence $f(G)=h(G)$.
\end{proof}

We call a connected graph $Z$ \emph{null} if $f(G+Z)=0$ for every graph $G$.

\begin{lemma}\label{lem:null}
Let $Z$ be a connected graph, and let $Z'<Z$ be a connected graph with at least two vertices. If every graph $H<Z$ without null
components satisfies $H\le Z'$, then $Z$ is null. In particular, $C_4$, $K_4^-$ and all $K_r$ with $r\ge3$ are null.
\end{lemma}

\begin{proof}
We use induction on the number of vertices of $G$. By \eqref{eq:sum}, $f(G+Z)$ is the negative sum of $f(H)$ over all
$H<G+Z$. Let $f(H)\ne0$. Then $H$ has no null component, and it has no component $Z$ by induction. So in a placement of $H$ in
$G+Z$ the component $Z$ holds a graph $<Z$ without null components. This is an induced subgraph of $Z'$, and therefore
$H\le G+Z'$. Conversely, $G+Z'<G+Z$. So $f(G+Z)$ is the negative sum of $f(H)$ over all $H\le G+Z'$, which is $-\tau(G+Z')=0$
because $Z'$ has an edge.

For $K_r$ with $r\ge3$ we take $Z'=K_{r-1}$. For $C_4$ and for $K_4^-$ we take $Z'=P_3$. All proper induced subgraphs of these
graphs are contained in $P_3$, except for the subgraph $K_3$ of $K_4^-$, which is null.
\end{proof}

In the same way we see that every connected vertex transitive graph $Z$ with at least three vertices is null: we take $Z$
without a vertex for $Z'$. For $G=0$ this is a case of \cite[Proposition~3.4]{Smith}.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

\subsection*{What a component can hold}

Let $X$, $a$, $b$ and $D_1,\dots,D_a$ be as in Theorem~\ref{thm:main}. The connected graphs with at most four vertices are $K_1$,
$K_2$, $P_3$, $K_3$, $P_4$, $K_{1,3}$, $C_4$, $W$, $K_4^-$ and $K_4$. So by Lemma~\ref{lem:null} every connected induced subgraph
of $X$ is null or one of the graphs $K_1$, $K_2$, $P_3$, $D_1,\dots,D_a$, $X$. This proves the last statement of the theorem.
Table~\ref{tab:hold} shows what the graphs $P_3$, $D_i$ and $X$ can hold if we consider only these graphs and allow $K_2$ only
once.

\begin{table}[ht]
\centering
\begin{tabular}{ll}
\toprule
component & what it can hold\\
\midrule
$P_3$ & $P_3$; or $K_2$; or at most two $K_1$\\
$D_i$ & $D_i$; or $P_3$; or $K_2$ and at most one $K_1$; or at most two $K_1$\\
$X$ & $X$; or one $D_i$; or $P_3$ and at most $b$ graphs $K_1$; or $K_2$ and at most one $K_1$; or at most $2+b$ graphs $K_1$\\
\bottomrule
\end{tabular}
\smallskip
\caption{What a component can hold.}\label{tab:hold}
\end{table}

This is easy to check for $P_3$, $P_4$ and $W$. Let $z$ be a vertex of $X$. Since $X$ is connected, $z$ has a neighbor in every
component of $X-z$. If there were three components, then $z$ and three such neighbors would form a claw. So $X-z$ has four
vertices, at most two components, and it is not a claw. This means that it is one of the graphs
\begin{equation}\label{eq:list}
  P_4,\quad W,\quad C_4,\quad K_4^-,\quad K_4,\quad P_3+K_1,\quad K_3+K_1,\quad 2K_2 .
\end{equation}
Every proper induced subgraph of $X$ is contained in some $X-z$. So $X$ can hold $P_3$ and $K_1$ together if and only if $b=1$. It
can hold $3K_1$ if and only if $b=1$, because $P_3+K_1$ is the only graph in \eqref{eq:list} that contains $3K_1$. It cannot
hold $4K_1$ or $K_2+2K_1$, but it can hold $K_2+K_1$ because $P_4$ and $W$ can.

The coefficient of $u^i$ in $(1-u)/(1-tu)$ is $1$ for $i=0$ and $t^i-t^{i-1}$ for $i\ge1$. By Lemmas~\ref{lem:vertices}
and~\ref{lem:edges} the components $K_1$ and $K_2$ therefore contribute the first two factors in \eqref{eq:F}. It remains to
consider the set $\MM$ of all graphs
\[
  G=kP_3+l_1D_1+\dots+l_aD_a+mX\qquad(k,l_1,\dots,l_a,m\ge0).
\]
Let $g(G)$ be the coefficient of $c^kd_1^{l_1}\cdots d_a^{l_a}x^m$ in $(1-t^2c)Y/(1-tcY)$. We have to show that $f(G)=g(G)$ for all
$G\in\MM$.

\subsection*{The numbers $\kappa$ and $\beta$}

\begin{lemma}\label{lem:count}
Let $G=kP_3+\sum_il_iD_i+mX$ and $H=k'P_3+\sum_il_i'D_i+m'X$ be in $\MM$, and put
\[
  e_i=l_i'-l_i,\qquad p=\sum_i\max(e_i,0),\qquad j=m-m',\qquad J=k+j-\sum_ie_i .
\]
\textup{(a)} $H\le G$ if and only if $p\le j$ and $k'\le J$.

\textup{(b)} If $H\le G$, then $\kappa(G;H)=2(J-k')+b(j-p)$.

\textup{(c)} Let $H\le G$ and $\kappa=\kappa(G;H)$. If $k'=J$, then $\beta(G;H)=t^\kappa$. If $k'<J$, then
$\beta(G;H)=\varepsilon(1-t^{-1})t^\kappa$, where $\varepsilon=1$ if all $e_i\ge0$ and moreover $b=1$ or $j=p$, and
$\varepsilon=0$ otherwise.
\end{lemma}

\begin{proof}
(a) By Table~\ref{tab:hold} a component of $G$ can hold at most one component of $H$. A component $X$ of $H$ can only be placed
in a component $X$ of $G$, a component $D_i$ in a component $D_i$ or $X$, and $P_3$ in every component. In a placement let $r$ be
the number of components $D_1,\dots,D_a$ of $H$ that are placed in components $X$ of $G$. Then $p\le r\le j$, because the
components $D_i$ of $G$ hold at most $l_i$ of the $l_i'$ components $D_i$ of $H$, and $m'$ components $X$ of $G$ hold an $X$. The
number of components of $G$ that hold neither $X$ nor one of the $D_i$ is $k+\sum l_i+m-m'-\sum l_i'=J$, so $k'\le J$. Conversely,
if $p\le j$ and $k'\le J$, then there is a placement with $r=p$: we put as many components $D_i$ of $H$ as possible into
components $D_i$, and the components $P_3$ into any of the remaining $J$ components.

(b) We count how many $K_1$ can be added to a placement. There are $J-k'$ empty components, and each of them takes two $K_1$, or
$2+b$ if it is an $X$. A component $X$ that holds $P_3$ takes $b$ of them, and all other components that are not empty take none. There
are $j-r$ components $X$ that are empty or hold $P_3$. So the number is $2(J-k')+b(j-r)$, and its largest value belongs to $r=p$.

(c) If $k'=J$, then no component is empty in any placement of $H$, so $K_2$ cannot be added, and $\beta(G;H)=t^\kappa$. Let
$k'<J$. By Table~\ref{tab:hold}, $K_2$ can only be placed in an empty component. If this is a $D_i$, or an $X$ with $b=0$, then
it takes one $K_1$ less than before. If it is a $P_3$, or an $X$ with $b=1$, then it takes two $K_1$ less.

Suppose first that some $e_i<0$, or that $b=0$ and $p<j$. In the placement with $r=p$ from (a) there is a component $D_i$ that
holds no $D_i$, or a component $X$ that holds neither $X$ nor one of the $D_i$. Since $k'<J$ we can place the components $P_3$ in
such a way that this component is empty. If we put $K_2$ there, we see that $\kappa(G;H+K_2)\ge\kappa-1$. By \eqref{eq:replace}
this is an equality, and $\beta(G;H)=0$.

Now let all $e_i\ge0$, and let $b=1$ or $j=p$. Take any placement of $H+K_2$ and its number $r$. If $K_2$ is in a component
$D_i$, then at most $l_i-1$ of the components $D_i$ of $H$ are in components $D_i$, and so $r\ge p+1$. This is impossible if
$b=0$, since then $r\le j=p$. If $b=1$, then the number of $K_1$ that can be added is $2(J-k')+(j-r)-1\le\kappa-2$. If $K_2$ is
not in a component $D_i$, then it is in a $P_3$, or in an $X$ and $b=1$, because for $b=0$ we have $r=j$ and no $X$ is empty. So
the number is $2(J-k')+b(j-r)-2\le\kappa-2$. The number $\kappa-2$ is reached if $r=p$: then all components $D_i$ hold a $D_i$,
and we put $K_2$ into one of the $J-k'$ empty components. So $\kappa(G;H+K_2)=\kappa-2$ and
$\beta(G;H)=t^\kappa-t^{\kappa-1}$.
\end{proof}

\subsection*{The sum over the components $P_3$}

By Lemma~\ref{lem:null} only the graphs $H\in\MM$ contribute to \eqref{eq:beta} if $G\in\MM$. Since $\beta(G;G)=1$, these
equations determine $f$ on $\MM$. We have $f(0)=1=g(0)$. So it is enough to show that
\begin{equation}\label{eq:S}
  S(G)=\sum_{H\in\MM,\ H\le G}\beta(G;H)\,g(H)=0\qquad\text{for all }G\in\MM,\ G\ne0 .
\end{equation}
The coefficient of $c^i$ in $(1-t^2c)Y/(1-tcY)$ is $Y$ for $i=0$ and $t^iY^{i+1}-t^{i+1}Y^i$ for $i\ge1$. With
$E_i=t^{-i}Y^{i+1}$ for $i\ge0$ and $E_{-1}=0$ it is $t^{2i}(E_i-E_{i-1})$ in all cases. We fix $l_1',\dots,l_a',m'$ with
$p\le j$, and we write $[V]$ for the coefficient of $d_1^{l_1'}\cdots d_a^{l_a'}x^{m'}$ in a power series $V$. By
Lemma~\ref{lem:count}, $\kappa(G;H)=2J+b(j-p)-2k'$. So the terms of \eqref{eq:S} for $k'=0,1,\dots,J$ have the sum
\[
  t^{2J+b(j-p)}\bigl[E_J-E_{J-1}+\varepsilon(1-t^{-1})E_{J-1}\bigr]=t^{2J+b(j-p)}\bigl[E_J-t^{-\varepsilon}E_{J-1}\bigr]
  =t^{J+b(j-p)}\bigl[Y^{J+1}-t^{1-\varepsilon}Y^J\bigr].
\]
The last step is also right for $J=0$. In this case $m'+\sum l_i'$ is the number of components of $G$. It is positive, so the
coefficient $[Y^0]$ is $0$.

\subsection*{The sum over a cone}

Let $U$ be the series that arises from $Y$ if we replace every $d_i$ by $d_i/t$ and $x$ by $x/t^{1+b}$. Its constant term is $1$,
its coefficients are in $\ZZ[t,t^{-1}]$, and \eqref{eq:Y} becomes
\begin{equation}\label{eq:U}
  (U-t)(1-t^{-b}xU)^{a+b-1}=(1-t)\prod_{i=1}^a(1-d_iU).
\end{equation}
Moreover $[Y^r]=t^{\sum l_i'+(1+b)m'}[U^r]$. Since $J+\sum l_i'+m'=k+\sum l_i+m$ and $j+m'=m$, we get
\begin{equation}\label{eq:s}
  S(G)=t^{k+\sum l_i+(1+b)m}\,s(l,m),\qquad s(l,m)=\sum_{l',m':\ p\le j}t^{-bp}\bigl[U^{J+1}-t^{1-\varepsilon}U^J\bigr].
\end{equation}
We fix $k$ and use \eqref{eq:s} to define $s(l,m)$ for all $l=(l_1,\dots,l_a)\in\ZZ^a$ and all $m\ge0$. The sum is finite,
because $0\le m'\le m$ and $0\le l_i'\le l_i+m$, and it is empty if some $l_i<-m$. So
\[
  \Phi=\sum_{l\in\ZZ^a,\ m\ge0}s(l,m)\,d_1^{l_1}\cdots d_a^{l_a}x^m
\]
is a power series in $x$ whose coefficients are Laurent series in $d_1,\dots,d_a$. We show that $\Phi=0$.

We have $d_1^{l_1}\cdots d_a^{l_a}x^m=\bigl(\prod_id_i^{-e_i}\bigr)x^j\cdot d_1^{l_1'}\cdots d_a^{l_a'}x^{m'}$, and $J$ and
$\varepsilon$ depend only on $k$, $j$ and $e=(e_1,\dots,e_a)$. If we fix $e$ and $j$ and sum over all $l_i'\ge0$ and $m'\ge0$, then
the coefficients of $U^{J+1}-t^{1-\varepsilon}U^J$, multiplied by their monomials, give back this series. Hence
\[
  \Phi=\sum_{e\in\ZZ^a,\ j\ge p}t^{-bp}\Bigl(\prod_id_i^{-e_i}\Bigr)x^j\bigl(U^{J+1}-t^{1-\varepsilon}U^J\bigr),\qquad
  J=k+j-\sum_ie_i .
\]
Let $\alpha_i=d_iU$ and $\xi=xU$. Since $U-t^{1-\varepsilon}=(U-t)-\varepsilon(1-t)$, this is
\[
  \Phi=U^k\bigl((U-t)K-(1-t)K_0\bigr),\qquad K=\sum_{e\in\ZZ^a,\ j\ge p}t^{-bp}\Bigl(\prod_i\alpha_i^{-e_i}\Bigr)\xi^j,
\]
where $K_0$ is the part of the sum $K$ with $\varepsilon=1$. Let $q=t^{-b}\xi$. The sum over $j\ge p$ gives
$\sum_jt^{-bp}\xi^j=q^p/(1-\xi)$, and $q^p$ is the product of the factors $q^{\max(e_i,0)}$. For a single index
\[
  \sum_{e\in\ZZ}\alpha^{-e}q^{\max(e,0)}=\frac{\alpha}{1-\alpha}+\frac1{1-q/\alpha}=\frac{1-q}{(1-\alpha)(1-q/\alpha)} .
\]
In $K_0$ all $e_i$ are at least $0$, and $j=p$ if $b=0$. Therefore
\[
  K=\frac1{1-\xi}\prod_{i=1}^a\frac{1-q}{(1-\alpha_i)(1-q/\alpha_i)},\qquad
  K_0=\frac1{(1-\xi)^b}\prod_{i=1}^a\frac1{1-q/\alpha_i} .
\]
All these series exist, because $q/\alpha_i=t^{-b}x/d_i$ is a multiple of $x$. If $b=0$, then $q=\xi$. So in both cases
$(1-\xi)^{b-1}(1-q)^a=(1-q)^{a+b-1}$, and
\[
  \Phi=U^kK_0\Bigl((U-t)(1-q)^{a+b-1}\prod_{i=1}^a\frac1{1-\alpha_i}-(1-t)\Bigr)=0
\]
by \eqref{eq:U}. So all $s(l,m)$ are $0$. This proves \eqref{eq:S} and Theorem~\ref{thm:main}.

\section{Schr\"oder numbers and Catalan numbers}\label{sec:numbers}

In \eqref{eq:Y} the variables occur only in the products $td_i$ and $tx$. So the coefficient of $d_1^{l_1}\cdots d_a^{l_a}x^m$ in
$Y$ is divisible by $t^{m+\sum l_i}$. Let $A$ be the power series in $d_1,\dots,d_a,x$ whose coefficient at this monomial is the
coefficient of $t^{m+\sum l_i}$ there. We get an equation for $A$ if we replace $d_i$ and $x$ by $d_i/t$ and $x/t$ in
\eqref{eq:Y} and then put $t=0$:
\begin{equation}\label{eq:A}
  A(1-xA)^{a+b-1}=\prod_{i=1}^a(1-d_iA).
\end{equation}
By Theorem~\ref{thm:main} the coefficient of $d_1^{l_1}\cdots d_a^{l_a}x^m$ in $A$ is
\begin{equation}\label{eq:lowest}
  \mu(nK_1,\;l_1D_1+\dots+l_aD_a+mX)\qquad\text{with}\qquad n=m+\sum_il_i .
\end{equation}

\begin{proof}[Proof of Corollary~\ref{cor:mu}]
Let $X$ be $P_5$ or the house. We consider only graphs without components $W$, that is, we put $d_i=0$ if $D_i=W$, and we write
$d$ for the variable of $P_4$. Then \eqref{eq:A} is the equation $A=1-dA+xA^2$ in both cases.

A \emph{Schr\"oder path} goes from $(0,0)$ to $(2n,0)$ with steps $(1,1)$, $(1,-1)$ and $(2,0)$, and never below the horizontal
axis. It is empty, or it consists of a level step $(2,0)$ and a Schr\"oder path, or of a step $(1,1)$, a Schr\"oder path, a step
$(1,-1)$ and another Schr\"oder path. So the generating function $B$ of these paths, in which $d$ marks the level steps and $x$
marks the steps $(1,1)$, satisfies $B=1+dB+xB^2$, and $A$ arises from $B$ if we replace $d$ by $-d$. Hence the coefficient of
$x^zd^y$ in $A$ is $(-1)^y$ times the number of Schr\"oder paths with $z$ steps $(1,1)$ and $y$ level steps. We get these paths
from the $\Cat_z$ paths without level steps if we insert $y$ level steps into the sequence of the other $2z$ steps, so there are
$\Cat_z\binom{2z+y}y$ of them. With $n=y+z$ this number is
\[
  \frac1{z+1}\binom{2z}z\binom{n+z}{2z}=\frac{(n+z)!}{(n-z)!\,z!\,(z+1)!}=T(n,z).
\]
This proves part (a) of Conjecture~\ref{conj:mu}, and $y=0$ gives part (b).

For the last statement we put $d=0$ in \eqref{eq:Y}. The equation is then $Y=1-t^2xY+txY^2$. So $Y$ arises from $A$ if we replace
$d$ by $t^2x$ and $x$ by $tx$, and the coefficient of $x^m$ in $Y$ is the sum of $(-1)^yT(m,m-y)\,t^{m+y}$ over $y=0,\dots,m$.
\end{proof}

Now let $X$ be any graph as in Theorem~\ref{thm:main}, and put $s=a+b$. This is the number of graphs among $P_4$, $W$ and
$P_3+K_1$ that $X$ contains. For $d_1=\dots=d_a=0$ equation \eqref{eq:A} is $A(1-xA)^{s-1}=1$. So the series $V=xA$ satisfies
$V=x(1-V)^{-(s-1)}$, and by Lagrange inversion the coefficient of $x^{n+1}$ in $V$, which is $\mu(nK_1,nX)$, is
$\frac1{n+1}$ times the coefficient of $z^n$ in $(1-z)^{-(s-1)(n+1)}$. For $n\ge1$ this is $0$ if $s=1$, it is
$\frac1{n+1}\binom{2n}n=\Cat_n$ if $s=2$, and it is $\frac1{n+1}\binom{3n+1}n$ if $s=3$. So Theorem~\ref{thm:five} holds for the
graphs $X$ of Theorem~\ref{thm:main}.

\section{The other graphs with five vertices}\label{sec:claw}

\subsection*{Graphs without $K_{1,3}$, $P_4$ and $W$}

Let $X$ be a connected graph with five vertices that contains none of these three graphs, and let $z$ be a vertex of $X$. If
$X-z$ is not connected, let $Z$ be a component of $X-z$ with at least two vertices, which exists because $X$ has no claw, and let
$w$ be a neighbor of $z$ in another component. If $z$ is joined to all vertices of $Z$, then $w$, $z$ and two adjacent vertices
of $Z$ form a paw. If not, then $Z$ has two adjacent vertices of which only one is joined to $z$, and these two form a $P_4$ with
$z$ and $w$. Both are impossible. So $X-z$ is connected, and by \eqref{eq:list} it is $C_4$, $K_4^-$ or $K_4$. In particular
$s=0$. Every graph $H<X$ is contained in one of these three graphs, and if it has no null component, then $H\le P_3$. If $X$
contains $P_3$, then $X$ is null by Lemma~\ref{lem:null} with $Z'=P_3$. If not, then $X=K_5$ is null as well. So
$\mu(nK_1,nX)=0$.

\subsection*{Lowest coefficients}

For graphs with a claw we do not look for the whole polynomials $f(G)$, but only for their lowest coefficients.

\begin{lemma}\label{lem:divisible}
If $G$ has $c$ components and no isolated vertices, then $t^c$ divides $f(G)$, that is, $\mu(nK_1,G)=0$ for all $n<c$.
\end{lemma}

\begin{proof}
We use \eqref{eq:kappa} and induction on the number of vertices of $G\ne0$. Let $H<G$ be a graph with $c'$ components and no
isolated vertices. In a placement of $H$ in $G$ at least $c-c'$ components of $G$ are empty, so $\kappa(G;H)\ge c-c'$. By
induction $t^{c'}$ divides $f(H)$, so $t^c$ divides $t^{\kappa(G;H)}f(H)$. Since $\kappa(G;G)=0$ and $\tau(G)=0$, it also divides
$f(G)$.
\end{proof}

For a graph $G$ with $c$ components and no isolated vertices let $\lambda(G)=\mu(cK_1,G)$. This is the coefficient of $t^c$ in
$f(G)$. By Lemma~\ref{lem:edges}, $\lambda(G+K_2)=-\lambda(G)$ if $K_2$ is not a component of $G$, and $\lambda(G+jK_2)=0$ if
$j\ge2$. We say that a graph $H\le G$ is \emph{tight} in $G$ if it has no isolated vertices, the same number of components as $G$,
and $H+K_1\not\le G$. If $G\ne0$ has no isolated vertices and no complete graph is a component of $G$, then
\begin{equation}\label{eq:tight}
  \sum_{H\text{ tight in }G}\lambda(H)=0 .
\end{equation}
This is the coefficient of $t^c$ in \eqref{eq:kappa}. Indeed, a graph $H$ with $c'$ components contributes to this coefficient
only if $\kappa(G;H)+c'\le c$. Every empty component of $G$ can take two $K_1$, so $\kappa(G;H)\ge2(c-c')$. It follows that
$c'\ge c$, and then that $c'=c$ and $\kappa(G;H)=0$.

We call a connected graph $Z$ \emph{weakly null} if $\lambda(G+Z)=0$ for all graphs $G$ without isolated vertices. Null graphs
are weakly null. For a connected graph $Z$ let $\WW(Z)$ be the set of all graphs $H<Z$, $H\ne0$, that have at most one component
$K_1$, at most one component $K_2$ and no weakly null component. For example, $\WW(P_4)=\WW(W)=\{P_3,\,K_2+K_1,\,K_2,\,K_1\}$.

\begin{lemma}\label{lem:weak}
Let $Z$ be a connected graph, and let $Z'<Z$ be a connected graph that is not complete. If $H\le Z'$ for all $H\in\WW(Z)$, then
$Z$ is weakly null. In particular, $K_{1,3}$, $K_{1,4}$, $K_{2,3}$, $K_{1,1,3}$ and the graph $K_{1,4}$ with an additional edge
are weakly null.
\end{lemma}

\begin{proof}
We show $\lambda(G+Z)=0$ by induction on the number of vertices of $G$. If $K_2$ is a component of $G$, this follows from the
formulas above, and if some $K_r$ with $r\ge3$ is a component of $G$, it follows from Lemma~\ref{lem:null}. So we may assume that
$G$ has no complete component, and then \eqref{eq:tight} holds for $G+Z$ and for $G+Z'$. Let $H\ne G+Z$ be a graph with
$\lambda(H)\ne0$ that is tight in one of the two. Then $H$ has at most one component $K_2$ and no weakly null component, and by
induction it has no component $Z$. So in a placement of $H$ or $H+K_1$ in $G+Z$ the component $Z$ is empty or holds a graph in
$\WW(Z)$. This graph is contained in $Z'$. Hence $H\le G+Z$ if and only if $H\le G+Z'$, and the same is true for $H+K_1$. So $H$
is tight in both graphs. The two sums \eqref{eq:tight} differ only by the term $\lambda(G+Z)$, and so this term is $0$.

We have $\WW(K_{1,3})=\{P_3,K_2,K_1\}$, and we can take $Z'=P_3$. After that we know that a graph with a component $K_{1,3}$ does
not belong to any set $\WW(Z)$. The induced subgraphs with four vertices are $K_{1,3}$ and $4K_1$ for $K_{1,4}$, $K_{1,3}$ and
$C_4$ for $K_{2,3}$, and $K_{1,3}$ and $K_4^-$ for $K_{1,1,3}$. So $\WW(Z)=\{P_3,K_2,K_1\}$ for these three graphs too, and again
we take $Z'=P_3$. For $K_{1,4}$ with an additional edge they are $K_{1,3}$, $W$ and $K_2+2K_1$. Here all graphs in $\WW(Z)$ are
contained in $Z'=W$.
\end{proof}

\begin{proof}[End of the proof of Theorem~\ref{thm:five}]
Let $X$ be a connected graph with five vertices that contains a claw. If the fifth vertex is joined to the center of the claw and
to $0$, $1$, $2$ or $3$ of its leaves, then $X$ is $K_{1,4}$, $K_{1,4}$ with an additional edge, the dart or $K_{1,1,3}$. If it is
joined to $1$, $2$ or $3$ leaves only, then $X$ is the fork, the banner or $K_{2,3}$. The fork, the banner and the dart are
defined in Figure~\ref{fig:five}. The other four graphs contain at most one of the graphs $P_4$, $W$ and $P_3+K_1$, and
$\mu(nK_1,nX)=\lambda(nX)=0$ by Lemma~\ref{lem:weak}.

The induced subgraphs with four vertices are $K_{1,3}$, $P_4$, $P_3+K_1$, $K_2+2K_1$ for the fork, $K_{1,3}$, $P_4$, $P_3+K_1$,
$C_4$ for the banner, $K_{1,3}$, $W$, $P_3+K_1$, $K_4^-$ for the dart, and $P_4$, $P_3+K_1$, $2K_2$ for $P_5$. So $s=2$ for all of
these graphs. If $X$ is the fork, the banner or $P_5$, then
\[
  \WW(X)=\{P_4,\;P_3+K_1,\;P_3,\;K_2+K_1,\;K_2,\;K_1\}.
\]
Let $X$ be the fork or the banner, and let $G=kP_3+lP_4+mX$. The equation \eqref{eq:tight} determines $\lambda(G)$ from the
numbers $\lambda(H)\ne0$ of the graphs $H<G$ that are tight in $G$. These graphs have the same form, or this form and one more
component $K_2$. Whether they are tight in $G$ depends only on what the components of $G$ can hold of $H$ and $H+K_1$, and for a
component $X$ this is $X$ or a graph in $\WW(X)$. So $\lambda(G)$ does not change if we replace $X$ by $P_5$. If $X$ is the dart,
then $W$ takes the place of $P_4$ in $\WW(X)$. Since $\WW(W)=\WW(P_4)$, the numbers $\lambda(kP_3+lW+mX)$ and
$\lambda(kP_3+lP_4+mP_5)$ are equal. In all three cases we get
$\mu(nK_1,nX)=\lambda(nX)=\lambda(nP_5)=\Cat_n$.
\end{proof}

It is easy to find all graphs $X$ with $s\ge2$. If $X$ contains $P_3+K_1$, then the fifth vertex is joined to the $K_1$ and to an
end, to the middle, to both ends, to an end and the middle or to all vertices of the $P_3$. This gives $P_5$, the fork, the
banner, the bull and the dart. Otherwise $X$ contains $P_4$ and $W$. Among the nine connected graphs that arise from $P_4$ if we
add a vertex, these are the house, the gem, the kite and the tadpole.

\section{Level numbers}\label{sec:levels}

\begin{proof}[Proof of Theorem~\ref{thm:uni}~\textup{(a)}]
Let $a_1,\dots,a_4$ and $b_1,\dots,b_4$ be the vertices of the two copies of $K_4$ in $Q$, and let $a_1b_1$ and $a_2b_2$ be the
two edges between them. An induced subgraph of $Q$ consists of $p$ of the vertices $a_\nu$, of $q$ of the vertices $b_\nu$, and of
$i$ of the two edges $a_1b_1$ and $a_2b_2$. Up to isomorphism it depends only on $p$, $q$ and $i$, and by symmetry we may assume
that $p\ge q$. We call it $(p,q)_i$.

Let $i=2$. Then $a_1,a_2,b_1,b_2$ are chosen, and every other vertex can be added. So all pairs $(p,q)$ with $2\le q\le p\le4$
occur. Let $i=1$, and let $a_1$ and $b_1$ be chosen. Then $a_2$ and $b_2$ are not both chosen, and so $q\le3$. All pairs with
$1\le q\le p\le4$ and $q\le3$ occur, because the vertices $a_2,a_3,a_4,b_3,b_4$ are free if $b_2$ is not chosen. Let $i=0$. If
$p=4$, then $b_1$ and $b_2$ are not chosen, and $q$ can be $0$, $1$ or $2$. The vertices $a_1,a_3,a_4,b_2,b_3,b_4$ give all pairs
with $0\le q\le p\le3$ and $p\ge1$. Table~\ref{tab:Q} shows the result. The graph $(1,1)_1$ is missing there, because it is
$K_2=(2,0)_0$. The other graphs are all different: $p$ is the number of vertices of the largest complete subgraph, $p+q$ is the
number of all vertices, and $\binom p2+\binom q2+i$ is the number of edges.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{cclc}
\toprule
vertices & number & induced subgraphs of $Q$ & connected\\
\midrule
$1$ & $1$ & $(1,0)_0$ & $1$\\
$2$ & $2$ & $(2,0)_0$, $(1,1)_0$ & $1$\\
$3$ & $3$ & $(3,0)_0$, $(2,1)_0$, $(2,1)_1$ & $2$\\
$4$ & $6$ & $(4,0)_0$, $(3,1)_0$, $(3,1)_1$, $(2,2)_0$, $(2,2)_1$, $(2,2)_2$ & $4$\\
$5$ & $5$ & $(4,1)_0$, $(4,1)_1$, $(3,2)_0$, $(3,2)_1$, $(3,2)_2$ & $3$\\
$6$ & $6$ & $(4,2)_0$, $(4,2)_1$, $(4,2)_2$, $(3,3)_0$, $(3,3)_1$, $(3,3)_2$ & $4$\\
$7$ & $2$ & $(4,3)_1$, $(4,3)_2$ & $2$\\
$8$ & $1$ & $(4,4)_2$ & $1$\\
\bottomrule
\end{tabular}
\smallskip
\caption{The $26$ graphs in $[K_1,Q]$. The last column counts the connected ones, which are those with $i\ge1$ or
$q=0$.}\label{tab:Q}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:uni}~\textup{(b)}]
We use the names of the vertices in Figure~\ref{fig:uni}. A connected induced subgraph $H\ne R$ of $R$ remains connected if we add
a vertex of $R$ that has a neighbor in $H$. So we find all of them if we delete vertices one by one and keep only connected
graphs. By symmetry we may first delete $z$, $v_1$ or $v_2$. This gives $C_6$, the cycle $zv_3v_4v_5$ with a vertex joined to
$v_3$ and another one joined to $v_5$, and two cycles $zv_1v_6v_5$ and $zv_3v_4v_5$ with a common edge. These three graphs are
different. If we delete one more vertex, then $C_6$ gives $P_5$, and each of the other two gives only $P_5$, the banner and graphs
that are not connected. A connected graph with four vertices in $R$ contains no triangle, so it is $P_4$, $K_{1,3}$ or $C_4$, and
all three occur. The only smaller ones are $P_3$, $K_2$ and $K_1$.
\end{proof}

Taking complements does not change the order in $\GG$. So $[K_1,Q]$ has the same level numbers as the interval from $K_1$ to the
complement of $Q$, which is $K_{4,4}$ without two edges that have no common vertex. The dip in the level numbers of $Q$ has a
simple reason: the pairs $(2,2)$ and $(3,3)$ with $p=q$ exist only for an even number of vertices. The same effect gives more.

\begin{proposition}\label{prop:peaks}
Let $m\ge2$ be even, and let $Q_m$ consist of two disjoint copies of $K_{2m}$ and $m$ edges between them without common vertices.
Let $r_k$ be the number of graphs with $k$ vertices in the interval $[K_1,Q_m]$ of $\GG$. Then $r_{k-1}<r_k>r_{k+1}$ for
$k=2m,2m+2,\dots,3m$. So the number of local maxima of the level numbers is not bounded.
\end{proposition}

\begin{proof}
As for $Q=Q_2$, the induced subgraphs are graphs $(p,q)_i$ with $0\le q\le p\le2m$ and $0\le i\le\min(q,m)$, and those with at
least three vertices are different for different triples. If $p+q\le3m$, then all these $i$ occur. Indeed, if we choose as few ends
of the $m$ edges as possible, then their number is $\max(p-m,0)+\max(q-m,0)\le m$, and we can take them from different edges, so
that $i=0$. From there we can exchange vertices one by one until $i=\min(q,m)$, and $i$ changes by at most $1$ in each step. So for
$3\le k\le3m$ the number $r_k$ is the sum of $\min(q,m)+1$ over all $q$ from $\max(k-2m,0)$ to $\lfloor k/2\rfloor$.

If we go from $k=2m-1$ to $2m$, we only get a new term for $q=m$. Let $2m\le k<3m$. If we go from $k$ to $k+1$, we lose the term
$k-2m+1$ for $q=k-2m$, and if $k$ is odd, we get a new term $m+1$ for $q=(k+1)/2$. So $r_{k+1}<r_k$ if $k$ is even, and
$r_{k+1}-r_k=3m-k>0$ if $k$ is odd. Finally, $r_{3m+1}\le r_{3m}-(m+1)$, because only the values $q=m+1,\dots,3m/2$ are possible for
$k=3m+1$.
\end{proof}

The same is true in $\GG^c$, where the terms for $q\ge1$ are $\min(q,m)$ instead of $\min(q,m)+1$.

An analogous conjecture for another poset, the permutations with pattern containment, was made by McNamara and Steingr\'imsson
\cite[Conjecture~9.4]{McS} in 2015. It was disproved in public repositories on 25 and 26 November 2026 \cite{Repos}.

Smith also asked whether the coatoms of $[H,G]$, that is, the maximal elements below $G$, are unique for every pair $H<G$
\cite[Question~5.3]{Smith}. If this means that $H$ and the set of coatoms determine $G$, then the answer is no: for $r\ge2$ the
intervals $[rK_1,K_{2,r}]$ and $[rK_1,K_{1,1,r}]$ have three elements each, and $K_{1,r}$ is the only coatom in both.

\section{Programs}\label{sec:programs}

Two Python programs without further packages accompany this paper as ancillary files. They compute with integers only, and each of
them runs for less than a minute on a desktop computer. The first one, \file{verify.py}, finds induced subgraphs by deleting
vertices and computes $\mu$ from its definition. It computes Table~\ref{tab:small} and the numbers that are compared with those of
Smith. It checks Corollary~\ref{cor:mu} for up to five components, Theorem~\ref{thm:main} for $8447$ graphs $G$ and all eleven
graphs $X$ that satisfy its conditions, Theorem~\ref{thm:five} for all $21$ graphs $X$ and $n\le4$, and
Lemmas~\ref{lem:vertices}, \ref{lem:edges}, \ref{lem:null} and~\ref{lem:divisible} for all $1253$ graphs with at most seven
vertices. Part (c) of Theorem~\ref{thm:uni} and the statements after this theorem rest on it. For them it goes through all
intervals $[H,G]$ of $\GG$ with $|G|\le8$ and of $\GG^c$ with $|G|\le7$. The second one, \file{second\_check.py}, shares no code
with the first. It decides $H\le G$ by placements, computes $\mu$ from the top of the interval, puts the values into
\eqref{eq:Y} instead of solving this equation, and compares them with numbers of Schr\"oder paths. It also checks
Lemma~\ref{lem:count} for $8525$ pairs of graphs, the level numbers in Theorem~\ref{thm:uni} and Proposition~\ref{prop:peaks},
and Table~\ref{tab:small} for $n\le6$, and it tests random sets for the property in Section~\ref{sec:almost}. Apart from this, only
the numbers in the next section depend on computations.

\section{Questions}

1. The next case is the path with six vertices. Here $\mu(nK_1,nP_6)$ is $-1$, $3$, $-14$, $81$ for $n=1,2,3,4$
\cite[Table~1]{Smith}, and the next two values are $-533$ and $3822$. Is the generating function algebraic? The method of
Section~\ref{sec:proof} does not apply directly, because $P_6$ can hold $P_3$ and $K_2$ at the same time.

2. Smith's proof for $P_5$ uses a bijection between critical chains and Dyck paths. Is there such a proof for the Schr\"oder paths
in Conjecture~\ref{conj:mu}(a), and for the bull? Its numbers count pairs of ternary trees \cite{OEIS}.

3. We do not know a forest $G$ for which the interval $[K_1,G]$ of $\GG$ is not unimodal. In $\GG^c$ there are such trees. For
example, take a vertex that is joined to two vertices with two more neighbors each and to one end of each of two paths $P_3$. This
tree has $13$ vertices, and up to isomorphism it has $1,1,1,2,3,5,9,8,9,7,5,2,1$ subtrees with $1,\dots,13$ vertices.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}